\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Universal permutation substitutions for noncommutative rank},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\im}{im}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathcal A}
\newcommand{\E}{\mathbb E}
\newcommand{\W}{\mathcal W}
\newcommand{\D}{\mathcal D}
\newcommand{\id}{\mathrm{id}}

\begin{document}
\title[Permutation substitutions for noncommutative rank]{Universal permutation substitutions for noncommutative rank}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 27, 2026}
\thanks{\textbf{AI disclosure.} OpenAI Codex generated this entire paper under the contributor's supervision, including the mathematical arguments, all proofs and the \LaTeX{} source.
It also carried out the literature search and proof checks.}

\begin{abstract}
    Given the number of variables and a relative error, we construct one tuple of permutation matrices whose substitution in every affine linear pencil approximates its noncommutative rank after normalization.
    The same tuple works over all fields and in all rectangular sizes.
    For any prescribed prime $p$ the permutations can be taken from the regular action of an explicit finite $p$-group.
    The estimate holds on every finite permutation action mapping equivariantly to this action.
    We prove that permuting the copies of each coefficient separately preserves normalized noncommutative rank.
    A finite tree then measures the rank deficit by means of the second Wong sequence.
    We obtain uniform relative approximation for matrices over a free group algebra with prescribed finite support.
    In one variable the worst relative error of a permutation is its number of cycles divided by its degree.
\end{abstract}

\maketitle

\section{Introduction}

Suppose that one has to choose matrices for the variables of a linear pencil before seeing any of its coefficients.
Can the rank of the resulting block matrix determine the rank over the free skew field to a prescribed relative accuracy?
We show that this is possible even if the ground field and the sizes of the coefficients are specified only after the choice has been made.

Let $X,Y$ be finite-dimensional vector spaces over a field $\F$ and let $A=(A_0,\ldots,A_d)$ be a tuple of linear maps from $X$ to $Y$.
Write
$$
    L_A=A_0+\sum_{i=1}^d x_i A_i,\qquad
    \A V=\sum_{i=0}^d A_i V .
$$
We use the formula
\begin{equation}\label{min}
    \rho(A)=\min_{V\le X}\big(\dim X-\dim V+\dim\A V\big)
\end{equation}
for the rank of $L_A$ over the free skew field $\D_d(\F)$ on $x_1,\ldots,x_d$.
Indeed, a choice of $V$ gives a zero rectangle with $\dim V$ columns and $\dim Y-\dim\A V$ rows in suitable bases.
Conversely, a common zero rectangle for the coefficients gives such a subspace with at least the indicated number of zero rows.
The identification follows from Fortin and Reutenauer \cite[Theorem~1]{FoRe2004}.
Giving $A_0$ its own variable produces a homogeneous pencil of the same noncommutative rank.

For a permutation $\sigma$ of a nonempty finite set $\Omega$ we put $P_\sigma e_u=e_{\sigma u}$.
Given permutations $\sigma_1,\ldots,\sigma_d$, set $\sigma_0=\id$ and
$$
    T_\sigma(A)=\sum_{i=0}^d P_{\sigma_i}\otimes A_i .
$$
If $G$ is generated by $g_1,\ldots,g_d$, we say that the action on $\Omega$ lies over $G$ if there is a map $\pi:\Omega\to G$ such that
\begin{equation}\label{over}
    \pi(\sigma_i u)=g_i\pi(u)\qquad(1\le i\le d,\ u\in\Omega).
\end{equation}
Such a map is necessarily onto since its image is nonempty and invariant under the generators and their inverses.
The permutations on $\Omega$ need not satisfy the relations of $G$.

\begin{theorem}\label{main}
    Let $d\ge1$, $0<\varepsilon<1$ and let $p$ be any prime.
    There is an explicit finite $p$-group $G$ with generators $g_1,\ldots,g_d$ such that for every finite action over $G$, every field $\F$ and every tuple $A$ as above,
    \begin{equation}\label{mainbound}
        (1-\varepsilon)\rho(A)
        \le \frac{\rk T_\sigma(A)}{|\Omega|}\le \rho(A).
    \end{equation}
    In particular one may take $\Omega=G$ and $\sigma_i u=g_i u$.
    Put
    $$
        D=\lceil 1/\varepsilon\rceil,\qquad
        N=1+d+\cdots+d^D.
    $$
    If $L$ is the least power of $p$ at least $N(N-1)/\varepsilon$, then $G$ can be taken of nilpotency class at most $D$ and order at most $L^{D(N-1)}$.
\end{theorem}

The construction uses the units $1+z_i$ in the ring of noncommutative polynomials modulo words longer than $D$, with coefficients modulo $L^D$.
The prime $p$ is independent of the characteristic of $\F$.
For fixed $d\ge2$ and $p$ the bound on the order is doubly exponential in $1/\varepsilon$.
For $d=1$ the optimal size of a permutation matrix, with no group restriction, is $\lceil1/\varepsilon\rceil$ (Proposition~\ref{pair}).

The scalar pencil $1-x_1$ already rules out exact recovery by any finite permutation tuple, since every permutation fixes the constant vector.
The difficulty in proving \eqref{mainbound} is to make the error proportional to $\rho(A)$ even when the coefficient matrices have arbitrarily many rows and columns compared with this rank.
We first permute copies of the coefficients, keeping them as separate maps.
Their noncommutative rank scales exactly with the number of copies (Proposition~\ref{lift}).
If the rank of their sum is too small, a single tree of depth $D$ gives a definite gain over the diagonal blocks (Lemma~\ref{gain}).
We choose the permutations so that a change of basis absorbs all but a small fraction of the off-diagonal contributions (Lemma~\ref{box}).

We give two further consequences.
In Section~\ref{words} the same construction, with a different accuracy parameter, works for all matrices supported on a prescribed finite subset of a free group.
In Section~\ref{lower} we show that a successful substitution controls the cycle count of every short reduced word.
In particular its group must be large even if the substitution itself is allowed to be intransitive.

\subsection*{Related results}
The characterization \eqref{min} and the second Wong sequence are the two starting points of our proof.
Ivanyos, Qiao and Subrahmanyam use this sequence to increase rank in matrix blow-ups \cite[Section~2.2 and Theorem~5.10]{IvQiSu2016}.
Their later algorithm computes noncommutative rank over arbitrary fields \cite[Theorem~1.5 and Section~5.2]{IvQiSu2018}.
See also Chatterjee and Mukhopadhyay \cite[Theorem~1]{ChMu2023} for a different algorithm over the rationals.
Bläser, Jindal and Pandey \cite[Definition~4.5 and Lemma~5.4]{BlJiPa2018} relate the number of initial steps of a Wong sequence inside the image to an approximation of commutative rank.
Here we keep track of the dimensions escaping the image at all these steps.

For small fields, divisibility of the maximum rank in a blow-up can fail \cite[Theorem~1.4]{DeMa2018}.
Iwamasa \cite[Theorem~1.1 and Corollary~1.2]{Iw2026} gives bounds for exact symbolic blow-ups in terms of coefficient ranks, allowing one exception.
Tyagi \cite{Ty2026} bounds the ratio of noncommutative rank to maximum scalar rank in characteristic zero.
Our question concerns one numerical substitution shared by pencils of unbounded size and coefficient rank.

A related choice of quantifiers occurs in polynomial identity testing.
The substitutions of \cite[Theorem~1.1]{OAI2026HitQ} and \cite[Theorem~1.1]{OAI2026HitP} detect nonzero polynomials given by division-free noncommutative formulas of bounded size, in characteristic zero and in a specified positive characteristic, respectively.
They have polynomial size in the parameters of those problems.
In Theorem~\ref{main} we ask for relative rank accuracy with no bound on the size of the pencil.

There is also a connection with approximation of ranks over group algebras.
Jaikin-Zapirain and López-Álvarez \cite[Conjecture~2 and Theorem~1.5]{JaLo2019} treat convergence in the space of marked groups over subfields of $\mathbb C$.
For a result over $\mathbb F_p$ along chains of open normal subgroups of a free-by-$\mathbb Z_p$ pro-$p$ group see Jaikin-Zapirain and Souza \cite[Theorem~8.1]{JaSo2026}.
In the effective approximation property of Boschheidgen \cite[Definition~2.2.8]{Bo2023Effective} the modulus may depend on the matrix.
We prescribe a particular finite quotient and obtain a relative estimate uniform in the matrix on a fixed support.
The condition of lying over this quotient is important to the proof.
We make no assertion about arbitrary residual chains.

\section{Permuting the copies of each coefficient}\label{lifts}

Replacing a coefficient by a direct sum of copies plainly scales the rank in \eqref{min}.
The same is true if the copies of different coefficients are permuted independently.
We first prove a statement about subspaces which allows the different permutations to be treated separately.

\begin{lemma}\label{couple}
    Let $U$ and $Z$ be random subspaces of $X$ and $Y$, respectively, with finitely supported laws.
    Suppose that for each $i$ there is a coupling of their laws in which $A_i U\subseteq Z$ almost surely.
    The coupling may depend on $i$.
    Then
    $$
        \E\dim U-\E\dim Z\le \dim X-\rho(A).
    $$
\end{lemma}

\begin{proof}
    Call a pair of laws satisfying the hypothesis admissible.
    Fix $\lambda>0$ and take the supremum $M$ over admissible pairs of the quantity
    $$
        J=\E\dim U-\E\dim Z+\lambda(\E\dim U)^2.
    $$
    This is finite.
    Choose a pair with $J>M-\delta$, where $\delta>0$.

    Take independent copies of each marginal and form two new pairs of laws, using intersections in both spaces for one pair and sums in both for the other.
    Both pairs are admissible.
    Indeed, for each $i$ one can perform the operations on two independent copies of the coupling for that $i$.
    Put
    $$
        a=\E\dim U-\E\dim(U\cap U'),
    $$
    where $U'$ is independent of $U$ with the same law.
    The two new means in $X$ are $\E\dim U-a$ and $\E\dim U+a$.
    The dimension formula in both spaces shows that the average of the two new values of $J$ is $J+\lambda a^2$.
    Hence $a\le\sqrt{\delta/\lambda}$.

    Sample a single $Z$ and, conditionally on it, sample $U_i$ according to the coupling for $A_i$.
    This is possible since all laws have finite support.
    Then $A_iU_i\subseteq Z$ for all $i$.
    Independently draw $U$ from the common input law.
    Consequently
    $$
        \dim\A U\le\dim Z+
        \sum_{i=0}^d\big(\dim U-\dim(U\cap U_i)\big).
    $$
    Apply \eqref{min} to each realization of $U$ and take expectations.
    Since $\E\dim(U\cap U_i)=\E\dim U-a$, we obtain
    $$
        M-\delta<J\le
        \dim X-\rho(A)+(d+1)\sqrt{\delta/\lambda}+\lambda(\dim X)^2 .
    $$
    Letting $\delta$ tend to zero and then $\lambda$ tend to zero proves the assertion, since the original difference of means is bounded by $M$ for every $\lambda>0$.
\end{proof}

\begin{proposition}\label{lift}
    Let $\tau_0,\ldots,\tau_d$ be arbitrary permutations of a set of size $b$.
    For $E_i=P_{\tau_i}\otimes A_i$ one has
    \begin{equation}\label{lifteq}
        \rho(E_0,\ldots,E_d)=b\rho(A).
    \end{equation}
\end{proposition}

\begin{proof}
    Using $V^b$ in \eqref{min} gives the upper bound.
    Fix $K\le X^b$ and set $H=\sum_i E_i K$.
    For an ordering of the coordinates and a coordinate $u$ let $K[u]$ denote the possible entries at $u$ of vectors in $K$ vanishing on all preceding coordinates.
    Successive projections give $\sum_u\dim K[u]=\dim K$.
    Define $H[u]$ in the same way.

    Choose a uniform random ordering and an independent uniform coordinate $u$.
    Let the two marginal laws be those of $K[u]$ and $H[u]$.
    For a fixed $i$, transport both the order and $u$ by $\tau_i$ on the output side.
    This leaves the output law unchanged and gives
    $$
        A_i K[u]\subseteq H[\tau_i u].
    $$
    Lemma~\ref{couple} yields $(\dim K-\dim H)/b\le\dim X-\rho(A)$.
    Taking the minimum proves \eqref{lifteq}.
\end{proof}

\section{A rank estimate on a finite tree}\label{tree}

Let $E_0,\ldots,E_d$ now be arbitrary maps from $U$ to $Z$.
Write $T=\sum_{i=0}^d E_i$, $I=\im T$ and $t=\rk T$.
For $D\ge1$ let $\W_D$ be the set of words of length at most $D$ in $1,\ldots,d$, including the empty word.
It has $N=1+d+\cdots+d^D$ elements.
Define $S_i$ on these coordinates by
$$
    (S_i v)_w=v_{wi}\quad (|w|<D),\qquad (S_i v)_w=0\quad (|w|=D).
$$
Thus the operator
$$
    M_D=I_N\otimes T+\sum_{i=1}^d S_i\otimes E_i
$$
has output $Tu_w+\sum_{i=1}^d E_i u_{wi}$ at an internal vertex and $Tu_w$ at a leaf.

\begin{lemma}\label{gain}
    For every $D\ge1$ one has
    \begin{equation}\label{gainineq}
        \rk M_D-Nt\ge D\rho(E_0,\ldots,E_d)-(D+1)t .
    \end{equation}
\end{lemma}

\begin{proof}
    Start with $H_0=0$ and put
    $$
        K_j=T^{-1}H_j,\qquad H_{j+1}=\sum_{i=1}^d E_i K_j .
    $$
    Both sequences are increasing by induction.
    Since $TK_j\subseteq H_j\subseteq H_{j+1}$, the omitted term $E_0K_j$ is contained in $H_{j+1}$.
    Hence these $H_j$ form the second Wong sequence for $T$ and the space spanned by all the $E_i$.
    Set
    $$
        h_j=\dim(H_j\cap I),\qquad z_j=\dim(H_j+I)-t .
    $$
    We have $\dim K_j=\dim U-t+h_j$ and $\dim H_j=h_j+z_j$.
    Applying \eqref{min} to $K_j$ gives
    $$
        h_{j+1}+z_{j+1}\ge \rho(E_0,\ldots,E_d)-t+h_j .
    $$
    Summing and using $h_D\le t$ yields
    \begin{equation}\label{escape}
        \sum_{j=1}^D z_j\ge D\rho(E_0,\ldots,E_d)-(D+1)t .
    \end{equation}

    In a tree of depth $j$ the possible root inputs when all outputs vanish form exactly $K_j$.
    At depth zero this is $\ker T$.
    At positive depth the children can independently take any values in $K_{j-1}$, since their subtrees are disjoint.
    Solvability at the root is therefore equivalent to $Tu_{\varnothing}\in H_j$.

    Project the image of $M_j$ onto the outputs away from the root.
    This projection has rank $d\,\rk M_{j-1}$.
    In its kernel only the outputs below the root are required to vanish, so the possible root outputs form $I+H_j$.
    Thus $\rk M_j=d\,\rk M_{j-1}+t+z_j$, with $M_0=T$.
    It follows that
    $$
        \rk M_D=Nt+\sum_{j=1}^D d^{D-j}z_j .
    $$
    Each $z_j$ is nonnegative, so \eqref{escape} proves the lemma.
\end{proof}

We will bound the left hand side of \eqref{gainineq} from above by a change of basis at each point of a permutation action.
Only the points where this change of basis fails to give the prescribed edge matrices will contribute to the bound.

\section{A finite quotient and a change of basis}\label{group}

For a commutative ring $R$ let $J_R$ be the algebra of polynomials without constant term in the noncommuting letters $z_1,\ldots,z_d$, with all words of length greater than $D$ set equal to zero.
Write $U_R=1+J_R$ in the algebra with identity.
This is a group since $J_R^{D+1}=0$.
The filtration by $1+J_R^j$ shows that its nilpotency class is at most $D$.
Indeed, modulo $J_R^{j+k}$ the elements of $1+J_R^j$ and $1+J_R^k$ commute.

For $f\in U_R$ write $f_w$ for the coefficient of the word $w$, so $f_{\varnothing}=1$.
There is a matrix representation
$$
    B(f)=I_N+\sum_{1\le |w|\le D} f_w S_w,\qquad
    S_{i_1\cdots i_k}=S_{i_1}\cdots S_{i_k}.
$$
The products satisfy $S_u S_v=S_{uv}$ with the same truncation, since the maps read the coordinate with the indicated suffix.
In particular $B(1+z_i)=I_N+S_i$.
Ordering words by length makes these matrices upper unitriangular.

Let $L\ge2$ be an integer, $q=L^D$ and $R=\mathbb Z/q\mathbb Z$.
In $U_R$ take
$$
    g_i=1+z_i,\qquad G=\langle g_1,\ldots,g_d\rangle .
$$
If $L$ is a power of $p$, then $|U_R|=L^{D(N-1)}$ is a power of $p$.
We need integral matrices even when the coefficient field has characteristic different from $p$.

\begin{lemma}\label{box}
    Suppose that $\Omega$ satisfies \eqref{over} and $b=|\Omega|$.
    There are integral upper unitriangular matrices $C_u$ of size $N$, one for each $u\in\Omega$, such that the total number of pairs $(i,u)$ with $1\le i\le d$ for which
    \begin{equation}\label{gauge}
        C_{\sigma_i u}=(I_N+S_i)C_u
    \end{equation}
    fails is at most $b(N-1)/L$.
\end{lemma}

\begin{proof}
    Let $F\subseteq U_{\mathbb Z}$ consist of the elements with
    $$
        0\le f_w<L^{|w|}\qquad(1\le |w|\le D).
    $$
    In $U_R$ let $H$ consist of the elements with $h_w$ a multiple of $L^{|w|}$ for every nonempty $w$.
    Each $x\in U_R$ has a unique decomposition $x=\bar f h$ with $f\in F$, $h\in H$, where the bar denotes reduction modulo $q$.
    To see this, proceed in order of increasing length and subtract from $x_w$ the already known terms
    $$
        \sum_{w=uv,\ |u|,|v|>0} f_u h_v .
    $$
    The remainder modulo $L^{|w|}$ determines $f_w$ uniquely, and the difference then determines $h_w$ modulo $q$.
    Here $L^{|w|}$ divides $q$.

    Write $f(x)$ for the first factor, taken over the integers.
    For uniform $x$ in $U_R$ this factor is uniform in $F$.
    Under left multiplication by $1+z_i$ over the integers precisely the coordinates $iv$ can change, each by the addition of $f_v$.
    For a given $iv$ the chance of leaving its interval is at most $1/L$, by conditioning on the shorter coordinates.
    If no interval is left, uniqueness of the decomposition gives
    $$
        f(g_i x)=(1+z_i)f(x).
    $$
    Summing the probabilities of failure over all $i$ gives at most $(N-1)/L$, since each nonempty word has a unique first letter.

    Choose a single uniform $a\in U_R$ and set $C_u=B(f(\pi(u)a))$ over the integers.
    For each $u$ the argument $\pi(u)a$ is uniform in the whole group $U_R$ and
    $\pi(\sigma_i u)a=g_i\pi(u)a$.
    The expected number of exceptions is at most $b(N-1)/L$, so some choice of $a$ works.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
    In Lemma~\ref{gain} use $E_i=P_{\sigma_i}\otimes A_i$.
    Put $b=|\Omega|$ and $t=\rk T_\sigma(A)$.
    Proposition~\ref{lift} gives $\rho(E_0,\ldots,E_d)=b\rho(A)$.
    In particular
    \begin{equation}\label{gain2}
        D b\rho(A)-(D+1)t\le\rk M_D-Nt .
    \end{equation}
    Group the coordinates of $M_D$ by $u\in\Omega$.
    With $B_0=I_N$ and $B_i=I_N+S_i$ for $i>0$, the contribution from $u$ to $\sigma_i u$ is $B_i\otimes A_i$.

    Start instead with $N$ copies of $T_\sigma(A)$, grouped in the same order.
    Precompose at each input $u$ by $C_u^{-1}\otimes I_X$ and postcompose at each output $v$ by $C_v\otimes I_Y$.
    The resulting operator has rank $Nt$.
    Its contribution on the same edge is
    $$
        C_{\sigma_i u} C_u^{-1}\otimes A_i .
    $$
    This agrees with the required block for $i=0$ and for every pair satisfying \eqref{gauge}.
    On any remaining edge the difference has rank at most $N\rk A_i\le N\rho(A)$.
    The last inequality follows by applying $\rk A_i\le\dim X-\dim V+\dim A_i V$ for every $V$.
    Even when edges coincide, subadditivity and Lemma~\ref{box} give
    $$
        \rk M_D-Nt\le b\,N(N-1)\rho(A)/L .
    $$
    Combining this with \eqref{gain2} yields the estimate
    \begin{equation}\label{rate}
        \frac{t}{b}\ \ge\
        \left(1-\frac{1+N(N-1)/L}{D+1}\right)\rho(A).
    \end{equation}
    The parameters in Theorem~\ref{main} give $(1+\varepsilon)/(D+1)\le\varepsilon$.
    For the upper bound, $T_\sigma(A)$ sends $V^b$ into $(\A V)^b$ for every $V$.
    This proves \eqref{mainbound}, including the case $\rho(A)=0$.
\end{proof}

\begin{corollary}\label{char}
    In characteristic $p$, take $G$ generated by the same $1+z_i$ in $U_{\mathbb F_p}$.
    For every action over this group,
    $$
        \frac{\rk T_\sigma(A)}{|\Omega|}\ge \frac{D}{D+1}\rho(A),
        \qquad |G|\le p^{N-1}.
    $$
    If $D+1$ is a power of $p$, the factor $D/(D+1)$ is sharp for this quotient.
\end{corollary}

\begin{proof}
    Take $C_u=B(\pi(u))$ over the prime field.
    Equation \eqref{gauge} now holds everywhere, so $\rk M_D=Nt$ in \eqref{gain2}.
    If $D+1=p^k$, then $g_1$ has order $p^k$, since
    $(1+z_1)^{p^j}=1+z_1^{p^j}$.
    In the regular action all its cycles have this length.
    For the scalar pencil $1-x_1$ the kernel consists of functions constant on these cycles, giving equality.
\end{proof}

\begin{remark}\label{modules}
    The proof of \eqref{rate} works with a real-valued rank on submodules.
    More precisely, let $X,Y$ be modules and use a family of submodules of finite direct sums of copies of $X,Y$ containing zero and the whole modules.
    Require closure under finite sums, intersections, direct sums and images and inverse images for the block maps used in the proof.
    These maps are generated by the $A_i$, identities, coordinate projections and inclusions under addition, subtraction, direct sums and composition.
    Suppose the rank $r$ is finite, monotone, zero at zero, additive on direct sums and satisfies
    $$
        r(BV+W)-r(W)=r(V)-r(V\cap B^{-1}W)
    $$
    for these maps and submodules.
    Use the infimum in \eqref{min} and measure a map by the rank of its image.
    The displayed identity for the identity map gives modularity.
    For $W=0$ it gives the projection formulas used in Sections~\ref{lifts} and \ref{tree}.
    The estimate in Lemma~\ref{couple} follows by adding the images one at a time, since each preimage of the accumulated sum contains $U\cap U_i$ when the sum starts at $Z$.
    The changes of basis and their inverses in Lemma~\ref{box} are integral.
    Each exceptional difference factors through $N$ copies of $A_i X$, which proves the same error bound.
    For example, on finite abelian groups one may take $r(V)=\log |V|$.
\end{remark}

\section{Matrices supported on words}\label{words}

Let $F_d$ be the free group on $x_1,\ldots,x_d$, and let $S$ be a fixed nonempty finite subset of $F_d$.
For rectangular matrices $A_w$ of the same size put
$$
    P=\sum_{w\in S} w A_w,\qquad
    P(\sigma)=\sum_{w\in S} P_{\sigma(w)}\otimes A_w .
$$
Here $\sigma(w)$ is obtained by substituting the permutations and their inverses.
Write $r(P)$ for the rank calculated in $\D_d(\F)$ by interpreting each inverse letter as the inverse of the corresponding free variable.
The length $|w|$ is reduced word length.

\begin{theorem}\label{support}
    Let $p$ be any prime and $0<\varepsilon<1$.
    Choose the group in Theorem~\ref{main} with accuracy parameter
    $$
        \eta=\frac{\varepsilon}{1+|S|\sum_{w\in S}|w|}.
    $$
    On every finite action over this group one has
    \begin{equation}\label{supportineq}
        (1-\varepsilon)r(P)
        \le \frac{\rk P(\sigma)}{|\Omega|}\le r(P)
    \end{equation}
    simultaneously for all fields and all coefficient matrices supported on $S$.
\end{theorem}

The main point here is that linearization adds an identity block.
An estimate relative to the rank of the larger matrix could give a poor estimate for $P$.
We first control the size of the added block by $r(P)$ itself.

\begin{proof}
    Write $r_w=\rk A_w$ and factor $A_w=B_w C_w$ through $\F^{r_w}$.
    Use an input $u$ and auxiliary variables $v_{w,j}$ of size $r_w$ for $1\le j\le |w|$.
    With $v_{w,0}=C_wu$, read $w$ from right to left.
    At step $j$ include in the output
    $$
        \begin{cases}
            v_{w,j}-x_i v_{w,j-1} &\text{for the letter } x_i,\\
            x_i v_{w,j}-v_{w,j-1} &\text{for the letter } x_i^{-1}.
        \end{cases}
    $$
    The remaining output is $\sum_w B_w v_{w,|w|}$.
    This defines an affine linear pencil $M$.
    The auxiliary block is triangular with invertible diagonal blocks over the free skew field and after every permutation substitution.
    Setting the auxiliary outputs equal to zero gives the value of $P$ on the original input.
    Thus, for $a=\sum_w |w|r_w$ and any finite permutation tuple of size $b$,
    \begin{equation}\label{lin}
        \rho(M)=a+r(P),\qquad \rk M(\sigma)=ba+\rk P(\sigma).
    \end{equation}
    Here $\rho(M)$ denotes \eqref{min} for the coefficients of $M$.
    The upper bound from Theorem~\ref{main} holds for arbitrary permutations, so \eqref{lin} already proves the upper bound in \eqref{supportineq} without any restriction on the action.

    Take a finite group quotient in which the words in $S$ are distinct.
    For completeness, on the finite ball of radius $\max_{w\in S}|w|$ extend each partial left translation by a generator to a permutation, matching unused inputs to unused outputs.
    The inverse permutation extends the partial translation by the inverse generator.
    Applied to the identity, the words in $S$ have distinct images.
    The group generated by these permutations is the required quotient.

    Evaluate $P$ on the regular action of this quotient of size $b$.
    In every block row the contributions of the distinct words lie in distinct block columns, so the projection of the image onto that row has dimension at least $\max_w r_w$.
    Choose a basis of the image from the scalar columns of the evaluated matrix.
    Each chosen column meets at most $|S|$ block rows.
    Summing the dimensions of the row projections therefore gives
    $$
        b\max_w r_w\le |S|\rk P(\sigma)\le b|S|r(P).
    $$
    In particular $a\le |S|r(P)\sum_w |w|$.
    Now take any action in the statement of the theorem.
    By \eqref{lin} and the lower bound of Theorem~\ref{main},
    $$
        \frac{\rk P(\sigma)}{|\Omega|}
        \ge r(P)-\eta\big(r(P)+a\big)\ge(1-\varepsilon)r(P).
    $$
\end{proof}

\begin{corollary}\label{tower}
    For each $d$ and prime $p$ there is a descending sequence of normal subgroups of $F_d$ of $p$-power index and trivial intersection with the following property.
    On each fixed finite support the normalized ranks on the regular quotients converge to $r(P)$ uniformly in relative error over all fields and all matrix sizes with $r(P)>0$.
    The same conclusion holds if at each stage one uses any finite action lying over the quotient at that stage.
\end{corollary}

\begin{proof}
    For $D=1,2,\ldots$ take the kernel of the map to $G$ in Section~\ref{group}, choosing $L$ to be the least power of $p$ at least $DN(N-1)$.
    The moduli $L^D$ divide the subsequent ones, and truncation and reduction take each generator to the corresponding earlier generator.
    Hence the kernels decrease.
    Equation \eqref{rate} gives relative error at most $1/D$ for pencils.
    The proof of Theorem~\ref{support} gives the claimed convergence.
    If $w$ is a nonidentity reduced word, the separating action used in that proof gives a nonzero evaluation of $1-w$.
    Thus $r(1-w)=1$ by the upper bound in \eqref{supportineq}.
    Eventually $1-w$ has nonzero evaluation on the regular quotients, so $w$ is outside the intersection.
\end{proof}

\section{Necessary sizes and cycle counts}\label{lower}

We finish with tests on individual permutation tuples.
Throughout, $c(\sigma)$ counts all cycles, including fixed points.

\begin{proposition}\label{pair}
    For a permutation $\sigma$ of size $b$, the largest relative loss
    $$
        1-\frac{\rk(I_b\otimes A+P_\sigma\otimes B)}{b\,\rho(A,B)}
    $$
    over pencils of positive rank is $c(\sigma)/b$ over every fixed field.
    Thus in one variable the least possible size in \eqref{mainbound} is $\lceil1/\varepsilon\rceil$.
\end{proposition}

\begin{proof}
    On a cycle of length $s$ discard one output, leaving
    $$
        y_j=Au_j+Bu_{j-1},\qquad 1\le j<s.
    $$
    Put $V_0=X$ and $V_j=A^{-1}(BV_{j-1})$.
    These subspaces decrease by induction.
    When $y_1,\ldots,y_j$ vanish the possible $u_j$ form exactly $V_j$.
    Thus after the preceding outputs have been set to zero, the $j$th output ranges over $AX+BV_{j-1}$, of dimension
    $$
        \dim X-\dim V_j+\dim BV_{j-1}
        \ge \dim X-\dim V_j+\dim(AV_j+BV_j)\ge\rho(A,B).
    $$
    Summing over the outputs and then the cycles proves the upper bound on the loss.
    The scalar pencil $1-x_1$ realizes that loss.
    A single cycle minimizes it.
\end{proof}

\begin{proposition}\label{cycle}
    Suppose that \eqref{mainbound} holds for all pencils over a fixed field on a tuple of size $b$.
    Every nonidentity reduced word $w$ satisfies
    \begin{equation}\label{cycles}
        c(\sigma(w))\le |w|\varepsilon b .
    \end{equation}
    Consequently, if $2s<1/\varepsilon$ for a nonnegative integer $s$, the group generated by the permutations has at least
    $$
        1+2d\sum_{j=0}^{s-1}(2d-1)^j
    $$
    elements.
    For a regular action this is a lower bound on $b$.
\end{proposition}

\begin{proof}
    Write $\ell=|w|$ and use the $\ell$ equations of the proof of Theorem~\ref{support} for this word, with scalar unknowns and $v_0=v_\ell$.
    There is no additional output.
    Over the free skew field the only solution is zero since $(1-w)v_0=0$ and $1-w$ is nonzero by the separating action above.
    The pencil has rank $\ell$.
    After substitution its kernel is parametrized by the fixed vectors of $P_{\sigma(w)}$, of dimension $c(\sigma(w))$.
    This proves \eqref{cycles}.
    A relation of length less than $1/\varepsilon$ would give $b$ cycles, contradicting \eqref{cycles}.
    Hence distinct reduced words of length at most $s$ give distinct permutations.
\end{proof}

There is also a lower bound on the permutation degree without any assumption on the action.

\begin{proposition}\label{size}
    If a tuple of size $b$ satisfies \eqref{mainbound} for all complex pencils, then
    $$
        \lfloor\varepsilon b\rfloor\ge\lceil\sqrt d\rceil .
    $$
\end{proposition}

\begin{proof}
    Put $t=\lfloor\varepsilon b\rfloor$.
    By testing $1-x_1$ we have $t\ge1$.
    All $d$ matrices $P_{\sigma_i}-I_b$, $1\le i\le d$, kill the constant vector and have image in the hyperplane of coordinate sum zero.
    They thus define maps between two spaces of dimension $b-1$.
    Every nontrivial linear combination has rank at least $b-t$ by the scalar pencil test, so their span has dimension $d$.
    A complex subspace of $n$ by $n$ matrices in which every nonzero matrix has rank at least $r$ has dimension at most $(n-r+1)^2$ by \cite[Proposition~6]{CuMoWi2007}.
    Taking $n=b-1$ and $r=b-t$ gives $d\le t^2$.
\end{proof}

Finally, even optimal behavior on each pair of homogeneous coefficients can miss a loss bounded away from zero.
Consider the alternating pencil
$$
    \begin{pmatrix}
        0&1&x_1\\
        -1&0&x_2\\
        -x_1&-x_2&0
    \end{pmatrix}.
$$
The alternating space is a classical example in the comparison of the two ranks (see also \cite[Theorem~1]{St2026Hall} for exact unrestricted blow-ups).
Its noncommutative rank is three in every characteristic.
Indeed, for each nonzero column $v$ the coefficient images of $v$ span the plane annihilated by $v^\top$, as is seen using any nonzero coordinate of $v$.
The sum of the coefficient images of the whole space is the whole space.
These two observations suffice in \eqref{min}.
After substituting permutation matrices $U,V$, the kernel consists of the vectors
$$
    (Vz,-Uz,z),\qquad VUz=UVz.
$$
Thus the relative loss is the number of cycles of the permutation with matrix $(UV)^{-1}VU$, divided by $3b$.
Take $U$ to be a full cycle of odd length $b\ge5$ and $V=U^2$.
Every relative permutation of two distinct members of $I_b,U,V$ is a full cycle.
Each pair therefore has worst loss $1/b$ by Proposition~\ref{pair}, after a common permutation of the outputs.
Yet the displayed pencil loses one third of its rank.
Determining the least universal degree for $d\ge2$ remains open here.


\begin{thebibliography}{99}
    \bibitem{BlJiPa2018} M. Bläser, G. Jindal and A. Pandey, \textit{A deterministic PTAS for the commutative rank of matrix spaces}, Theory Comput. \textbf{14} (2018), no. 3, 1--21.

    \bibitem{Bo2023Effective} J. Boschheidgen, \textit{Finite dimensional approximations of operators related to groups and their applications}, Ph.D. thesis, Universidad Autónoma de Madrid, 2023.

    \bibitem{ChMu2023} A. Chatterjee and P. Mukhopadhyay, \textit{The noncommutative Edmonds' problem re-visited}, \href{https://arxiv.org/abs/2305.09984v1}{arXiv:2305.09984v1} (2023).

    \bibitem{CuMoWi2007} T. Cubitt, A. Montanaro and A. Winter, \textit{On the dimension of subspaces with bounded Schmidt rank}, \href{https://arxiv.org/abs/0706.0705v1}{arXiv:0706.0705v1} (2007).

    \bibitem{DeMa2018} H. Derksen and V. Makam, \textit{The regularity lemma is false over small fields}, \href{https://arxiv.org/abs/1812.02223v1}{arXiv:1812.02223v1} (2018).

    \bibitem{FoRe2004} M. Fortin and C. Reutenauer, \textit{Commutative/noncommutative rank of linear matrices and subspaces of matrices of low rank}, Sém. Lothar. Combin. \textbf{52} (2004), Art. B52f, 12 pp.

    \bibitem{IvQiSu2016} G. Ivanyos, Y. Qiao and K.~V. Subrahmanyam, \textit{Non-commutative Edmonds' problem and matrix semi-invariants}, \href{https://arxiv.org/abs/1508.00690v2}{arXiv:1508.00690v2} (2016).

    \bibitem{IvQiSu2018} G. Ivanyos, Y. Qiao and K.~V. Subrahmanyam, \textit{Constructive non-commutative rank computation is in deterministic polynomial time}, \href{https://arxiv.org/abs/1512.03531v6}{arXiv:1512.03531v6} (2018).

    \bibitem{Iw2026} Y. Iwamasa, \textit{Blow-up size for the noncommutative rank of linear symbolic matrices with low-rank coefficients}, \href{https://arxiv.org/abs/2611.31963v1}{arXiv:2611.31963v1} (2026).

    \bibitem{JaLo2019} A. Jaikin-Zapirain and D. López-Álvarez, \textit{The strong Atiyah and Lück approximation conjectures for one-relator groups}, \href{https://arxiv.org/abs/1810.12135v4}{arXiv:1810.12135v4} (2019).

    \bibitem{JaSo2026} A. Jaikin-Zapirain and H. Souza, \textit{Sylvester domains and pro-$p$ groups}, Doc. Math. \textbf{31} (2026), 453--502.

    \bibitem{OAI2026HitQ} OpenAI, \href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/One-Rational-Matrix-Hitting-Point-for-Noncommutative-Formulas-September-24-2026/One-Rational-Matrix-Hitting-Point-for-Noncommutative-Formulas-September-24-2026.pdf}{\textit{One rational matrix hitting point for noncommutative formulas}}, preprint, September 24, 2026.

    \bibitem{OAI2026HitP} OpenAI, \href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Uniform-Matrix-Hitting-Points-in-Every-Positive-Characteristic-October-4-2026/uniform-matrix-hitting-points-positive-characteristic.pdf}{\textit{Uniform matrix hitting points in every positive characteristic}}, preprint, October 4, 2026.

    \bibitem{St2026Hall} M.~D. Stapleton, \textit{Non-commutative rational identity testing and Edmonds' problem: exact blow-up hierarchy $d^*=1<2<3$ via Hall's $M_2$-identity, characteristic-$q$ jumps, and a mechanical second Wong sequence verifier}, Zenodo, version 1.0.0 (2026), \href{https://doi.org/10.5281/zenodo.25221364}{doi:10.5281/zenodo.25221364}.

    \bibitem{Ty2026} K. Tyagi (contributor), \textit{Noncommutative rank versus rank for matrix spaces of dimension $s$}, \href{https://hexagonmath.org/2612.07273v1}{Hexagon 2612.07273v1} (2026).
\end{thebibliography}
\end{document}